\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[margin=2.65cm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={How Many Cycle Lengths Can a Unique Quotient Require?},pdfauthor={Nuutti Kuosa},pdfsubject={Division of finite dynamical systems}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem*{question}{Open question}
\newtheorem*{unnumberedremark}{Remark}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Len}{\operatorname{Len}}
\title{How Many Cycle Lengths Can a Unique Quotient Require?}
\author{Nuutti Kuosa}
\date{23 November 2026}
\begin{document}
\maketitle

\begin{abstract}
Given two permutations \(A\) and \(B\), suppose there is just one finite
dynamical system \(X\), up to isomorphism, whose direct product with \(A\)
is \(B\). How many different cycle lengths can \(X\) have?
For every sufficiently large \(k\) we construct a divisor with \(k\)
cycle lengths and a target with exactly \(k+1\). Their unique quotient
has asymptotically \(\tfrac12 k^2\log_2\log k\) distinct cycle lengths.
Every one of these lengths is absent from the target.
The divisor is fixed once \(k\) is chosen. Its cycles have lengths \(M/p\),
where \(M\) is the product of the first \(k\) primes and \(p\) runs over
those primes. The proof chooses a set containing almost all the first
\(k\) primes. Each quotient cycle omits exactly two primes of this set.
A congruence fixes the number of
states assigned to each missing pair. Smaller primes then distinguish
several forced cycle lengths within each pair.
\end{abstract}

\section{A quotient whose lengths are absent from its product}

Let \(C_d\) denote one cycle of length \(d\), and let \(mC_d\) denote
\(m\) disjoint copies. A permutation is a sum of such cycles. Two
permutations are isomorphic when each cycle length occurs with the
same multiplicity in both. In the product \(C_aC_b\) both coordinates
advance one step at a time. A pair returns to its starting point after
\(\lcm(a,b)\) steps, so the \(ab\) states form
\(\gcd(a,b)\) cycles of that length. Thus \(C_2C_3=C_6\):
both factor lengths disappear from the product. In a division equation
\(AX\cong B\), we call the known factor \(A\) the \emph{divisor}.
How many lengths can disappear when the quotient \(X\) is uniquely determined?

Write \(\Len(Y)\) for the set of distinct cycle lengths of \(Y\).
Let \(P_k=\{p_1,\ldots,p_k\}\) be the first \(k\) primes in increasing
order and set \(M=\prod_{p\in P_k}p\).
Our divisor has one cycle for each prime omitted from this product.

\begin{theorem}[A unique quotient with many cycle lengths]\label{cor:division}
For every sufficiently large \(k\) there is a permutation \(B_k\) with
exactly \(k+1\) distinct cycle lengths such that, for
\[
                         A_k=\sum_{p\in P_k} C_{M/p},
\]
the equation \(A_kX\cong B_k\) has exactly one solution \(X_k\) up
to isomorphism among all finite dynamical systems. As \(k\to\infty\),
\[
 |\Len(X_k)|\sim \tfrac12 k^2\log_2\log k,
 \qquad \Len(X_k)\cap\Len(B_k)=\varnothing .
\]
\end{theorem}

A finite dynamical system here is a finite set with a map to itself.
If the product is a permutation, a nonperiodic state in either factor
would give a nonperiodic state in the product. Thus every candidate
quotient in the theorem is already a sum of cycles. Throughout,
\(\log\) denotes the natural logarithm.

For a finite instance, take \(k=271\). The construction in
Remark~\ref{rem:slow} gives a target with \(272\) distinct lengths
whose unique quotient has \(29\,915\). We begin with a much smaller
example in which the quotient can be recovered by hand.

\clearpage
\paragraph{Recovering a quotient by hand.}
Take the first three primes, so that \(M=30\). Consider
\[
 (C_{15}+C_{10}+C_6)X
       =8C_{15}+7C_{10}+5C_6+3C_{30}.
\]
The divisor has 31 states and the target 310, so \(X\) has ten.
Each possible length \(d\) in \(X\) divides 30, since \(d\) divides
every product length to which its cycle contributes. Look at the eight
15-cycles. Only multiplication by \(C_{15}\) can produce them.
An odd \(d\) contributes \(d\) copies of \(C_{15}\), one for each
state of \(C_d\), while an even \(d\) produces 30-cycles. We have
therefore counted eight states of odd period. The remaining two
states force one \(C_2\). In the same way the seven 10-cycles leave
three states of period divisible by 3, and the five 6-cycles leave
five states of period divisible by 5. They force one \(C_3\) and one
\(C_5\). These cycles exhaust the ten states, and multiplication verifies
the answer \(X=C_2+C_3+C_5\).

\paragraph{Can the same counts give two quotients?}
Keep the known factor \(A_3=C_{15}+C_{10}+C_6\). Write \(s_p\) for
the number of states whose period is divisible by \(p\). The two sums
\[
                      3C_{10}+2C_{15}
             \qquad\text{and}\qquad 6C_5+C_{30}
\]
each have 60 states and give \(s_2=s_3=30\) and \(s_5=60\).
Multiplying either by \(A_3\) gives \(30C_{15}+30C_{10}+37C_{30}\).
Since \(s_5=60\) already requires sixty states, these are two distinct
minimum-size realisations of the same marginals.

\paragraph{Where the large number of lengths comes from.}
To force a quotient, we will choose counts \(s_p\) for which exactly
one sum \(X_0\) attains the smallest size. Then we take \(B=A_kX_0\).
Any quotient of \(B\) by \(A_k\) must have the counts read from \(B\)
and the size \(|B|/|A_k|=|X_0|\). It is therefore the same minimum-size
sum \(X_0\). Lemma~\ref{lem:division} justifies this reading of the counts.

We say that a cycle \emph{misses} \(p\) if its length is not divisible
by \(p\). To force many lengths, choose a set \(Q\) containing almost all the
first \(k\) primes. Arrange the counts so that every cycle in a
smallest realisation omits exactly two primes of \(Q\). There are about
\(k^2/2\) choices for the missing pair. A congruence determines the
number of states assigned to each pair. A second set of primes,
called markers, then forces about \(\log_2\log k\) different lengths
for \emph{each} pair. Eisenbrand and Shmonin~\cite{es} give an earlier
example in which a unique sum uses every one of a chosen set of integer
vectors. Here every length \(d\) dividing the integer \(M\) is available.
The proof must explain why all competing choices fail.
Section~\ref{sec:lower} gives the construction.
Section~\ref{sec:quotientproof} returns to the product and
proves Theorem~\ref{cor:division}.

\paragraph{Relation to division algorithms.}
Dor\'e et al.\ find a connected quotient in polynomial time when one
exists~\cite{dore2026}. For sums of cycles, Bridoux et al.\ can count
all quotient classes in polynomial time for each fixed divisor~\cite{bridoux}.
Thus their result applies to each fixed \(A_k\), with a polynomial
degree that can depend on \(k\). Does a single polynomial bound suffice
to find a quotient when \(k\) varies and the input permutations are
given by their transition tables? Theorem~\ref{cor:division} shows
that the only answer can contain more than any fixed multiple of
\(k^2\) distinct lengths. The running time for this divisor family
remains open.

Crespelle, Phan and Richard describe all cycle-sum quotients by recursion
on the number of primes~\cite[Theorem~3.8]{cpr}. In their notation our
question asks how large \(\operatorname{card}(X)\), the number of distinct
lengths, can be when that recursion has a single quotient to describe~\cite[\S2.1]{cpr}.
For unrestricted explicit divisors, deciding existence is NP-complete
even for permutations~\cite[Theorem~1]{kuosadiv}. For background on the
semiring of finite dynamical systems and the equations studied in it,
see~\cite{dennunzio2018,naquin,porrecarolland}.

\section{What the product tells us about the quotient}\label{sec:marginals}

\subsection*{Reading the target}
For a finite set \(P\) of primes let \(M_P=\prod_{p\in P}p\).
Consider a sum \(X=\sum_{d\mid M_P}x_d C_d\), where \(x_d\) is
the number of \(d\)-cycles. Each cycle contributes \(d\) states.
The \emph{marginal at \(p\)} counts the states on all cycles whose
length is divisible by \(p\). Thus
\[
       |X|=\sum_{d\mid M_P}d x_d,\qquad
       s_p(X)=\sum_{\substack{d\mid M_P\\p\mid d}}d x_d
       \quad(p\in P).
\]
Distinct primes may count the same state. For example, a single
6-cycle contributes six to each of \(s_2\) and \(s_3\), but only
six to \(|X|\). In the notation used below, \emph{size} always counts
states and \emph{support size} always counts distinct cycle lengths.

\begin{samepage}
\begin{lemma}[Reading the marginals from a product]\label{lem:division}
Let \(k\ge2\) and \(M=M_{P_k}\). Suppose the cycle lengths of the
permutation \(B\) belong to \(\{M\}\cup\{M/p:p\in P_k\}\).
Write \(B(\ell)\) for the multiplicity of \(C_\ell\) in \(B\), taking a missing
length to have multiplicity zero. Then \(A_kX\cong B\) holds exactly
for sums of cycles with lengths dividing \(M\) that satisfy
\[
             |X|=|B|/|A_k|,\qquad
             s_p(X)=|X|-B(M/p)\quad(p\in P_k).
\]
\end{lemma}
\end{samepage}
\begin{proof}
A nonperiodic state \(x\) would make \((a,x)\) nonperiodic for every
state \(a\) of \(A_k\). Thus \(X\) is a sum of cycles. Each length \(d\)
in \(X\) divides the product length \(\lcm(d,M/p)\), which in turn
divides \(M\). Since \(M\) is squarefree, there are just two outcomes:
\[
 C_{M/p}C_d=
 \begin{cases}
    d\,C_{M/p}, & p\nmid d,\\
    (d/p)\,C_M, & p\mid d .
 \end{cases}
\]
Summing over the cycles of \(X\) gives
\begin{equation}\label{eq:product}
 A_kX=\sum_{p\in P_k}\bigl(|X|-s_p(X)\bigr)C_{M/p}
                  +\left(\sum_{p\in P_k}\frac{s_p(X)}p\right)C_M .
\end{equation}
The \(k\) shorter lengths are distinct. Their coefficients give exactly
the stated marginals. Conversely, once these coefficients agree, the
equality of the two total sizes fixes the remaining coefficient at \(M\).
\end{proof}

\subsection*{Choosing a size that forces a quotient}
For any nonnegative vector \(s=(s_p)_{p\in P}\) with \(p\mid s_p\),
let
\[
       F(s)=\min\{|X|:s_p(X)=s_p\text{ for every }p\in P\},
\]
where the allowed lengths divide \(M_P\). A realisation always exists:
\(\sum_p(s_p/p)C_p\) has these marginals. We allow the empty sum for
\(s=0\). An \emph{optimum} is a realisation with \(F(s)\) states.
Removing a fixed point changes none of the marginals, so an optimum
contains no fixed point.

For a target in Lemma~\ref{lem:division}, first check that
\(n=|B|/|A_k|\) is an integer and each \(s_p=n-B(M/p)\) is nonnegative.
Divisibility by \(p\) then follows by reducing
\(n\sum_{a\in P_k}M/a=MB(M)+\sum_{a\in P_k}(M/a)B(M/a)\)
modulo \(p\), since only the terms indexed by \(a=p\) survive.
The lemma shows that a quotient exists exactly when \(F(s)\le n\):
one can add \(n-F(s)\) fixed points to an optimum. In particular, if
\(n=F(s)\), the quotients are precisely the optima. This last observation
is how we will force uniqueness. An arbitrary quotient can be larger
than an optimum. For \(A_2=C_2+C_3\), for instance, \(C_1+C_2\) is a
three-state quotient of \(3C_2+C_3+C_6\) whose marginals already occur
on the two-state system \(C_2\).

\begin{unnumberedremark}[An interpretation using group actions]
Let the cyclic group of order \(M\) act on \(X\) by sending its generator
to one time step. The subgroup of order \(p\) fixes the states of period
dividing \(M/p\), so its fixed-point count (its \emph{mark}) is
\(|X|-s_p\). Together with \(|X|\), the mark at the trivial subgroup,
the product thus gives \(k+1\) of the \(2^k\) subgroup marks. The full
collection determines each \(x_d\) in order of increasing \(d\).
A \(d\)-cycle contributes all \(d\) states after \(m\) steps if \(d\mid m\),
and zero otherwise. The fixed-point count is therefore
\(\sum_{d\mid m}d x_d\) for each \(m\mid M\). This is the finite case
of the mark formula for cyclic actions~\cite[author version, (2-6-1) and (2-6-4)]{dress}.
\end{unnumberedremark}

\section{Forcing many different cycle lengths}\label{sec:lower}

\subsection{A cycle for each pair of missing primes}

Return to the ten-state quotient \(C_2+C_3+C_5\). Its three lengths can
also be read as the three pairs of primes they miss. For instance,
missing \(2\) and \(3\) leaves \(30/(2\cdot3)=5\). With a set \(Q\)
of \(q\ge3\) primes there are \(\binom q2\) possible pairs. We want
several lengths for each pair. Multiplying its base length by different
primes outside \(Q\) gives such lengths. We call these primes
\emph{markers}. Can the marginals force every one of the resulting cycles?

Write \(L=\prod_{a\in Q}a\). For a pair \(e=\{a,b\}\) put
\(d_e=d_{ab}=L/(ab)\), and let \(H=\sum_e d_e\), where \(e\) ranges over
all unordered pairs in \(Q\). Choose a set \(R=\{r_1<\dots<r_t\}\) of
marker primes outside \(Q\), with \(t\ge1\). Let \(w_0=0\), \(w_h=r_1+\cdots+r_h\)
and \(w=w_t\). The condition \(r_h>w_{h-1}\) for every \(h\) says
that each marker exceeds the sum of all smaller markers.
Taking one cycle for each pair and each marker gives
\[
 X_0=\sum_e\sum_{h=1}^t C_{d_e r_h},\qquad n=|X_0|=wH.
\]
In each group of cycles indexed by \(e\) there are \(w d_e\) states.
The marker \(r_h\) occurs on cycles with \(r_h H\) states in total.

It helps to see both kinds of information in one example. Take
\(Q=\{11,13,17\}\) and \(R=\{2,3\}\), so \(w=5\) and \(H=41\).
The three groups of \(X_0\) are
\[
\begin{array}{c|r|c|r}
\text{missing pair }e & d_e & \text{cycle lengths} & \text{states}\\ \hline
 \{11,13\} &17&34,\ 51&85\\
 \{11,17\} &13&26,\ 39&65\\
 \{13,17\} &11&22,\ 33&55
\end{array}
\]
We know the three group sizes because we built the table. To recover
it we are given only the size, 205 states, and the marginals. For
example, \(85+65=150\) states miss \(11\), and \(51+39+33=123\) states
carry \(3\). Can these overlapping counts recover the table?

\begin{lemma}[Forcing the cycles of each missing pair]\label{lem:marked}
Take \(P=Q\cup\{r_1,\ldots,r_t\}\) and \(s=s(X_0)\). Suppose
\begin{equation}
 w\sum_{b\in Q\setminus\{a\}}\frac1b<1\qquad(a\in Q). \label{eq:pair-row-budget}
\end{equation}
Then \(F(s)=n\), and \(X_0\) is the only realisation of size \(n\).
It has \(t\binom q2\) different cycle lengths.
\end{lemma}

\begin{proof}
First we show that every cycle of a competing sum must miss exactly
two primes. Once the cycles fall into pair groups, we can determine the
size of each group and finally the cycles that fill it.

\emph{Which primes can a cycle miss?}
For \(a\in Q\), let \(b_a=n-s_a\) count the states of \(X_0\) on cycles
whose lengths are not divisible by \(a\). By construction,
\[
 b_a=w\sum_{b\ne a}d_{ab}=\frac{L}{a}\, w\sum_{b\ne a}\frac1b
 <\frac{L}{a}.
\]
Each state of \(X_0\) misses two primes, so \(\sum_{a\in Q}b_a=2n\).
Summing \(b_a<L/a\) gives \(2n<L\rho\), where
\(\rho=\sum_{a\in Q}1/a\). The inequality for \(a=\max Q\) in
\eqref{eq:pair-row-budget} gives \(\rho<1/w+1/\max Q<2\). Thus \(n<L\).

Take any realisation \(Y\) of these marginals with \(N=|Y|\le n\).
A cycle containing all primes of \(Q\) would use at least \(L>N\)
states. A cycle missing only \(a\) has length divisible by \(L/a\).
None of its states would be counted by \(s_a\), but only
\(N-s_a\le n-s_a=b_a<L/a\) states of \(Y\) are missing from this
count. Thus each state of \(Y\) is counted in at most \(q-2\)
of the marginals indexed by \(Q\). In \(X_0\) every state is counted
exactly \(q-2\) times. Hence
\[
 (q-2)n=\sum_{a\in Q}s_a\le(q-2)N.
\]
Since \(q\ge3\), this forces \(N=n\) and equality at each state. Every
cycle of \(Y\) therefore misses exactly two primes of \(Q\).

\emph{How large is each group?}
A cycle missing exactly \(a,b\) has length divisible by \(d_{ab}\).
Write \(d_{ab}z_{ab}\) for the total size of this group in \(Y\).
Since \(N=n\), exactly \(n-s_a=b_a\) states of \(Y\) miss \(a\). Hence
\begin{equation}
 \sum_{c\ne a} d_{ac}z_{ac}=b_a=\sum_{c\ne a}d_{ac}w.
 \label{eq:pair-mass-row}
\end{equation}
This is where the classical one-row result applies. With \(H_a=L/a\),
the coefficients \(d_{ac}=H_a/c\) are complementary products. A row
total below \(H_a\) has at most one nonnegative representation by these
numbers~\cite[arXiv version, Proposition~1(a) and Example~12]{gor}.
Remark~\ref{rem:related} gives the semigroup interpretation. Here the
congruence can be seen directly.

In the example, the row for \(11\) reads
\(17z_{11,13}+13z_{11,17}=150\).
Modulo \(13\) it gives \(z_{11,13}\equiv5\pmod {13}\), while
\(17z_{11,13}\le150\) leaves just \(z_{11,13}=5\).

In general, reduction of \eqref{eq:pair-mass-row} modulo \(b\ne a\)
isolates \(d_{ab}z_{ab}\) because every other coefficient is divisible by \(b\),
and \(d_{ab}\) is invertible modulo \(b\). Hence \(z_{ab}\equiv w\pmod b\).
Both \(z_{ab}\) and \(w\) lie in \([0,b)\), because multiplying either
by \(d_{ab}\) gives at most \(b_a<L/a=b\,d_{ab}\). Thus \(z_{ab}=w\).
This reasoning also recovers a different prescribed value for each
group whenever the corresponding row totals still satisfy \(b_a<L/a\).
We will use that observation again when every marginal is required to be positive.

\emph{Which cycles can fill a group?}
Return to the example. Each group now has size five in its own units.
Its cycles bearing \(3\) use a multiple of three units. Six would
exceed five, so their contribution is zero or three.
The observed total \(123=3(17+13+11)\) requires all three groups to
contribute three. Each group thus contains its cycle marked \(3\).
Two units remain in each group. The observed \(2\)-marginal is
\(82=2(17+13+11)\), so every group must use both units on its
cycle marked \(2\). Two unmarked copies would give too small a marginal.

Measure the size of group \(e\) in units of \(d_e\). Its total is \(w\).
Cycles bearing the largest marker \(r_t\) contribute a multiple of
\(r_t\). As \(w=w_{t-1}+r_t<2r_t\), that contribution is either \(0\)
or \(r_t\). Summing the maximal contributions over all groups gives
\(\sum_e d_e r_t=s_{r_t}\). Every group must therefore attain its maximum.
It contains exactly one cycle of length \(d_e r_t\). Removing this cycle
from each group leaves normalised size \(w_{t-1}\) in each and leaves all
smaller marker marginals intact. Descending through the markers recovers
every cycle of \(X_0\). The missing pair and the marker can both be read
from the prime factors of a length, so all \(t\binom q2\) lengths differ.
\end{proof}

With no markers, taking one copy of \(C_{d_e}\) for each pair already
forces \(\binom q2\) lengths under \eqref{eq:pair-row-budget} with \(w=1\).
The first two parts of the proof give each group normalised size one.
The ten-state example has \(Q=\{2,3,5\}\) and \(w=1\) in this
unmarked case. Even the largest row sum, \(1/2+1/3\) at \(a=5\),
is below one, so these two steps already force \(C_2+C_3+C_5\).
Appendix~\ref{app:pair-checks} explains both the need for the strict marker
inequality and the connection between one row and numerical semigroups.

\subsection{The unique quotient for the first \texorpdfstring{\(k\)}{k} primes}\label{sec:quotientproof}

\begin{proof}[Proof of Theorem~\ref{cor:division}]
The lemma gives \(t\binom q2\) lengths. To make the pair count large,
we want \(q\sim k\). To fit many markers into each pair, we need room for
their sum \(w\) in the row inequalities. Each row uses at most
\(\rho=\sum_{a\in Q}1/a\) in reciprocal weights, so \(w\rho<1\) suffices.
We can achieve both goals by reserving the smaller primes for markers.

Take \(j_0=\lceil k/\log\log k\rceil\) and \(Q=\{p_{j_0},\ldots,p_k\}\).
This discards only \(o(k)\) primes from \(Q\). Since \(p_j\sim j\log j\)
by the prime number theorem,
\[
 \rho=\sum_{a\in Q}\frac1a
 \le\frac{q}{p_{j_0}}=O\!\left(\frac{\log\log k}{\log k}\right).
\]
Choose a budget \(W=\lfloor\log k/(\log\log k)^2\rfloor\) for the sum
of the markers. Then \(W\to\infty\) and \(W\rho=O(1/\log\log k)\).
Start with \(2\) and repeatedly take the least prime larger than the
running sum. The first markers are \(2,3,7,13\), with sums \(2,5,12,25\).
Stop before the next sum would exceed \(W\). Each chosen prime is at
most \(W<p_{j_0}\) for large \(k\), so the two prime sets are disjoint.
In the infinite greedy sequence the least prime above \(w_h\) is
\((1+o(1))w_h\) by the prime number theorem. Hence
\(w_{h+1}/w_h\to2\). Averaging the logarithms of these ratios gives
\(\log w_h/h\to\log 2\). The stopping rule \(w_t\le W<w_{t+1}\)
now gives \(t\sim\log_2 W\sim\log_2\log k\).

Apply Lemma~\ref{lem:marked} to \(Q\cup R\). Use the resulting \(X_0\)
unchanged over all of \(P_k\). The unused primes \(u\) have \(s_u=0\),
so no cycle of a competing realisation can contain them. The lemma
therefore still gives \(X_0\) as the unique minimum, of size \(n=wH\).

Set \(B_k=A_kX_0\). Any quotient of \(B_k\) by \(A_k\) has size \(n\)
and, by Lemma~\ref{lem:division}, the marginals of \(X_0\). It must
therefore equal \(X_0\) up to isomorphism. To count the lengths of
\(B_k\), use \eqref{eq:product}. For \(a\in Q\), a pair containing
\(a\) gives a cycle missing \(a\). For \(r\in R\), a cycle carrying a
different marker misses \(r\), since \(t\ge2\) for large \(k\).
For an unused \(u\) we have \(n-s_u=n>0\). Thus \(n-s_p>0\) for every \(p\), and
\(\sum_p s_p/p>0\) because some prime occurs. The target has exactly
the \(k+1\) lengths \(M\) and \(M/p\).

Each length of \(X_0\) omits two primes of \(Q\); a target length omits
at most one. The two length sets are disjoint. Finally
\[
      |\Len(X_0)|=t\binom q2\sim\tfrac12 k^2\log_2\log k .
\]
\end{proof}

\subsection{Can every prime occur in the quotient?}

The division theorem is now proved. Some primes in its construction
have zero marginal, which immediately rules out any length divisible
by them. Is that shortcut essential? We can require each prime to
occur on some cycles and to be absent from others. Keeping the
missing pairs will also let us compare this example with the upper
bound in Corollary~\ref{cor:pairclass}.

\begin{remark}[extending the prime set]\label{rem:lift}
Suppose \(Q\cup R\subseteq P_k\), where \(R=\{r_1,\ldots,r_t\}\).
One way to incorporate the unused primes \(U=P_k\setminus(Q\cup R)\)
is to multiply every length by \(D=\prod_{u\in U}u\). The resulting
witness has size \(Dn\), original prime marginals \(Ds_p\), and
marginal \(Dn\) for every \(u\in U\). If \(U\) is nonempty, these last
marginals force every realisation of size at most \(Dn\) to have exactly
\(Dn\) states, all on cycles with lengths divisible by \(D\). Dividing
the lengths by \(D\) recovers the original instance. Thus the lifted
optimum is unique and its support is unchanged. For \(U=\varnothing\)
this is the identity. The cost of this simple construction is that the
marginals for \(u\in U\) are saturated.
\end{remark}

\begin{samepage}
\begin{theorem}[Positive marginals in every coordinate]\label{thm:lower}
For all sufficiently large \(k\) there is a marginal vector \(s\) on
\(P_k\) with entries below \(M\) and a unique minimum-size realisation
\(X\). Each \(p\in P_k\) occurs on some cycles of \(X\) and is absent
from others, so \(0<s_p<F(s)\). For some \(Q\subseteq P_k\), every
cycle of \(X\) misses exactly two primes of \(Q\). Moreover,
\[
 |\Len(X)|\ge\bigl(\tfrac12-o(1)\bigr)k^2\log_2\log k .
\]
\end{theorem}
\end{samepage}

\begin{proof}
Keep \(Q,R,w\) and the parameter choices from the proof of
Theorem~\ref{cor:division}. It remains to introduce the unused primes
without saturating their marginals or losing uniqueness.

\emph{Where do the unused primes go?}
Let \(U=P_k\setminus(Q\cup R)\). Its cardinality is \(o(k)\) and
all its primes are below \(p_{j_0}=o(p_k)\). A positive proportion
of the \(k\) primes exceed \(0.8p_k\), again by the prime number theorem.
Assign to each \(u\in U\) a pair \(e(u)\) of such primes, with disjoint
endpoints for different \(u\). Large endpoints give a small base length
\(d_{e(u)}\). We will use this to make the entire \(u\)-marginal fit
just one cycle. Set
\[
 X_1=X_0+\sum_{u\in U}C_{u d_{e(u)}}, \qquad n=|X_1|.
\]
Let \(z_e^0\) be the normalised size of group \(e\) in \(X_1\). It
equals \(w+u\) on a chosen pair \(e(u)\) and \(w\) elsewhere.
Each row contains at most one chosen pair. Thus, writing \(u_*=\max(U\cup\{0\})\),
\[
 \frac{a b_a}{L}=\sum_{b\ne a}\frac{z^0_{ab}}{b}
 \le w\rho+\frac{u_*}{0.8p_k}=o(1),
 \qquad b_a=n-s_a(X_1).
\]
In particular \(b_a<L/a\) for every row and
\(n/L\le(\rho/2)\max_a(ab_a/L)<1\) for large \(k\).
By the first two parts of the lemma, any realisation of the marginals of
\(X_1\) of size at most \(n\) has size exactly \(n\). Every cycle in
it misses a pair, and every group has its prescribed size \(d_ez_e^0\).

\emph{Recovering the additional cycles.}
Let \(d_{\min}=\min_f d_f\). Our choice of endpoints gives
\[
 d_{e(u)}\le\frac{L}{(0.8p_k)^2}<\frac{2L}{p_k^2}\le 2d_{\min}.
\]
In a competing optimum, write \(x_{f,m}\) for the multiplicity of
length \(d_fm\), where \(m\) is a product of primes outside \(Q\).
The \(u\)-marginal of \(X_1\) is \(u d_{e(u)}\). Dividing by \(u\) gives
\[
 d_{e(u)}=\sum_{\substack{f,m\\u\mid m}}d_f(m/u)x_{f,m}.
\]
Every positive term costs at least \(d_{\min}\), so there is just one.
Its integer coefficient \((m/u)x_{f,m}\) must also be one. Hence
\(m=u\), \(x_{f,m}=1\), and \(d_f=d_{e(u)}\) forces \(f=e(u)\).
This identifies the cycle carrying each \(u\), including its group.
Removing all these cycles restores size \(w\) in each group in normalised
units. The marker argument from the lemma then recovers \(X_0\).

Every prime of \(Q\) is present on cycles from some pairs and missing
from cycles of other pairs. Each marker occurs on its own cycles and
is absent from cycles bearing another marker, since \(t\ge2\) for
large \(k\). Each unused prime was assigned to exactly one cycle.
Thus \(0<s_p<n<L\le M\) for every \(p\). The divisibility \(p\mid s_p\)
holds by definition. Finally the unique optimum uses
\[
 t\binom q2+|U|=\bigl(\tfrac12+o(1)\bigr)k^2\log_2\log k
\]
different lengths. The quadratic factor counts the pairs. The extra
factor counts the markers that the marginals can distinguish within
each pair.
\end{proof}

\begin{remark}[finite sizes]\label{rem:slow}
The asymptotic factor grows slowly. One concrete instance with all
marginals strictly below \(F(s)\) uses the first \(271\) primes.
Take \(R=\{2\}\), \(Q=\{p_{27},\ldots,p_{271}\}\), and assign the
remaining 25 primes to disjoint pairs from the 50 largest primes of
\(Q\), pairing largest with smallest. The unique optimum has
\(\binom{245}{2}+25=29\,915\) lengths. The single marker is absent
from the 25 private cycles. Appendix~\ref{app:pair-checks} verifies
the numerical conditions, gives a sufficient threshold for the
asymptotic choice of parameters, and compares finite choices of markers.
\end{remark}

\begin{samepage}
\section{How large could the support be in general?}\label{sec:generalbound}

Our construction gives a unique minimum-size realisation. Other
marginals can have several such realisations. How many lengths does
one really need if one may choose among them?

For the primes \(2,3,5,7\), consider \(s=(20,9,20,14)\). Both
\[
              3C_3+2C_7+2C_{10}
       \qquad\text{and}\qquad C_3+4C_5+C_6+C_{14}
\]
have these marginals and have 43 states. This is the minimum. A cycle
whose length contains two of \(3,5,7\) would contribute at least their
product to both marginals, exceeding the smaller one. The states
counted by these three primes are therefore disjoint and already
number \(9+20+14=43\). We need at least three distinct lengths, one
for each prime. The first sum achieves three and the second uses four.
\par\end{samepage}

Write \(r(s)\) for the fewest lengths among realisations of size \(F(s)\).
For the worst case over \(P_k\), call \(s\) \emph{admissible} when
\(p\mid s_p\) and \(0\le s_p<M\) for every \(p\). The bound \(s_p<M\)
makes the following maximum finite. Lemma~\ref{lem:division} also
applies to larger marginals. In symbols,
\[
 r(s)=\min_{\substack{s(X)=s\\|X|=F(s)}}|\Len(X)|,\qquad
 m(k)=\max_{s\ {\rm admissible}}r(s).
\]
Theorem~\ref{thm:lower} supplies the lower bound below. Exchanging
cycles in an optimum will give the upper bound.
\[
 m(k)\ge\bigl(\tfrac12-o(1)\bigr)k^2\log_2\log k,
 \qquad m(k)=O(k^2\log k).
\]
Section~\ref{sec:upper} sharpens the upper bound for missing pairs.

\begin{lemma}[Distinct subsets give distinct marginal vectors]\label{lem:es}
Fix any finite nonempty prime set \(P\). Let \(X\) minimise the number of
distinct lengths among the minimum-size realisations of \(s\).
For each of its \(r\) distinct lengths, take one copy of that cycle.
The \(2^r\) subsets of these cycles have different marginal vectors. In
particular, with \(\sigma\) the sum-of-divisors function,
\[
 r\le \sum_{p\in P}\log_2\!\left(1+
                  \min\{s_p/p,\,\sigma(M_P/p)\}\right)
       =O(|P|\log M_P).
\]
\end{lemma}
\begin{proof}
Any subset is a minimum-size realisation of its own marginals.
Replacing it by a smaller realisation would improve \(X\).
Suppose two distinct subsets have the same marginals. Their sizes
must then agree. Cancel the common cycles. Each side still has a cycle,
since each remaining length contains a prime. Replace one side by the
other as many times as the multiplicities in \(X\) allow. Each replacement
preserves size and marginals and uses only lengths already present.
When one length is exhausted we have an optimum with fewer distinct
lengths, a contradiction.

Divide the \(p\)-coordinate of a subset sum by \(p\). It is an integer
between 0 and \(s_p/p\). It is also at most \(\sigma(M_P/p)\): each
possible contribution \(d/p\) is a different divisor of \(M_P/p\), used
at most once. Counting the possible coordinate vectors gives the displayed
bound. For \(P=P_k\), \(\log M=\sum_{j\le k}\log p_j\sim k\log k\)
by the prime number theorem, giving the asserted upper bound on \(m(k)\).
\end{proof}

The subset-sum exchange appears in Eisenbrand and Shmonin~\cite[Lemma~3]{es}.
Their Corollary~5(i) gives a sparse optimum by adding a coordinate for
the objective value. Aliev et al.~\cite[proof of Theorem~1]{aliev2018}
use optimality directly: when both signs of an exchange are feasible,
its cost must be zero. Here the divisor structure gives the additional
coordinate bound \(\sigma(M_P/p)\), since the subsets use each length
at most once.

In integer programming, each nonempty subset \(S\) of the primes gives
a column. Its cycle has length \(d_S=\prod_{p\in S}p\) and contributes
\(d_S\) states to every marginal indexed by \(S\). Including size as
the last coordinate gives the column \(d_S(\mathbf 1_S,1)\), where
\(\mathbf 1_S\) is the incidence vector of \(S\). All \(2^{|P|}-1\)
nontrivial lengths are available. The minimum number of columns used
to reach a target \(b\) is often written \(m_0(b)\). Its maximum over
targets is an integer Carath\'eodory rank~\cite{aliev2017,aadlo,ach}.
Our targets have the particular form \((s,F(s))\).
In numerical semigroups the analogous count
of distinct generators is called the \(0\)-length~\cite{cdop}.
General bounds for integer matrices appear in Aliev et al.~\cite{aliev2018}
and Berndt et al.~\cite{bjms}. Jansen et al.~\cite{jansen2025} force
many distinct configurations in bin packing. In our setting the entire
matrix is prescribed by the primes before the marginals are chosen.

\subsection*{Which lengths would a search have to consider?}
A different count arises when we use the lengths in the input and the
size of the quotient to list possible lengths \(d\). In the support
test of Bridoux et al., \(d\) is a candidate when it fits in the
quotient and its products with the divisor's cycles all have lengths
present in the target. The candidates absent from the
target form the \emph{principal support}. Specifying the multiplicity
of each of these lengths determines at most one quotient~\cite[Lemma~11]{bridoux}.

For the family of Theorem~\ref{cor:division}, write \(n=|X_k|\).
The candidate set is exactly \(\{d:d\mid M,\ d\le n\}\).
Indeed, for \(d\mid M\), each \(\lcm(M/p,d)\) is either \(M/p\) or \(M\),
and both occur in \(B_k\). Conversely any candidate divides one of these
product lengths and thus divides \(M\). For large \(k\) the shortest target
length \(M/p_k\) exceeds \(n\). To see this, recall that the construction
takes \(Q=\{p_{j_0},\ldots,p_k\}\) and \(n<L=\prod_{p\in Q}p\).
Since \(j_0=\lceil k/\log\log k\rceil\) and \(p_k\sim k\log k\),
we have \(M/L\ge2^{j_0-1}>p_k\). Thus every candidate belongs to the
principal support. Fix a missing pair \(a,b\in Q\). Its marked cycle
of length \(r_1 L/(ab)\) fits in the quotient, so every divisor of
\(L/(ab)\) fits as well. This gives at least \(2^{|Q|-2}\) candidates
out of at most \(2^k\) divisors of \(M\).

In short, \(2^{\Theta(k)}\) lengths pass this test, and the only quotient
uses \(\sim\tfrac12 k^2\log_2\log k\) of them. In terms of the number
of input states \(N=|A_k|+|B_k|\), the latter count is
\((\log N)^{2+o(1)}\). Indeed, \(N=|A_k|(1+n)\),
\(M/2\le|A_k|\le kM\) and \(n<M\), so
\(\log N=\Theta(\log M)=\Theta(k\log k)\). Even the candidate count
is \(N^{o(1)}\). Finding compatible multiplicities is a separate
algorithmic question.

\section{How sharp is the missing-pair construction?}\label{sec:upper}

In the construction of Theorem~\ref{thm:lower}, each length misses a
pair of primes from a common set \(Q\). Could one force substantially
more lengths by adding more markers to each pair? Under the same
inequalities on the missing mass, the answer is no
(Corollary~\ref{cor:pairclass}). To see why, group the lengths by their
missing pair. Members of a group share a large divisor. After removing
it, we can record a subset of lengths by a few small sums. If two
subsets give the same sums, an exchange reduces the support.

\subsection*{Exchanges within a partition of the lengths}

We give the argument for any partition. For a group \(g\), choose a
positive common divisor \(D_g\) of its lengths and put
\[
       w_g=\sum_{d\in g}\frac{d}{D_g}.
\]
Each distinct length occurs once in this sum. For example, if a group
contains \(3C_6+2C_{30}\), taking \(D_g=6\) gives \(w_g=1+5=6\),
while its actual number of states divided by \(D_g\) is \(3+2\cdot5=13\).
The first quantity bounds the sum of one copy of each selected length
after division by \(D_g\). The second is the normalised mass that an
exchange must preserve.

\begin{samepage}
\begin{theorem}[Grouping criterion]\label{thm:grouping}
Let \(X\) be a minimum-size realisation of nonzero marginals \(s\),
and write \(n=F(s)\). Partition \(\Len(X)\) into \(G\) nonempty
groups, with common divisors \(D_g\) as above, and set \(W=\sum_g w_g\).
There is an optimum \(X'\) with \(\Len(X')\subseteq\Len(X)\) such that
for every real \(T\ge2\),
\[
 |\Len(X')|\le
 G\log_2\!\left(1+\frac WG\right)+\pi(T)\log_2(n+1)
     +\sqrt{2}\,\frac W{\sqrt T}.
\]
Here \(\pi(T)\) is the number of primes at most \(T\).
\end{theorem}
\end{samepage}

The first term accounts for one sum per group with \(w_g\le T\).
The second allows one marginal for each prime up to
\(T\). The last bounds all the lengths in the remaining groups.

\begin{proof}
Keep the original set of available lengths, the prescribed marginals
and the number of states in each group. Among all realisations with
these data, choose one, \(Y\), with the fewest distinct lengths. Its
size is still \(n\), so \(Y\) is an optimum. We will use the same \(Y\)
for every \(T\).

First consider a group with \(w_g>T\). If \(Y\) uses \(h\) lengths
in this group, their quotients \(d/D_g\) are distinct positive integers,
so \(h(h+1)/2\le w_g\). The total number of lengths used in these
groups is at most \(\sum_{w_g>T}\sqrt{2w_g}\le\sqrt{2}\,W/\sqrt T\).

It remains to count the lengths in the groups with \(w_g\le T\).
Take a subset \(E\) of these lengths, one copy of each. Record the
normalised sum \(\sum_{d\in E\cap g}d/D_g\) for each such group \(g\)
and the marginal \(\sum_{d\in E:\,p\mid d}d\) for each prime \(p\le T\).
These data determine the subset's other marginals as well. Indeed, if
\(p>T\) divides a length \(d=D_gm\) in one of the groups, then
\(m\le w_g\le T\), so \(p\mid D_g\). Every state counted in that
group contributes to the \(p\)-marginal. The recorded group sum
determines that contribution.

If two different subsets had the same data, their difference would
give an exchange with coefficients in \(\{-1,0,1\}\) preserving every
group's mass and every marginal. Since all lengths are positive and
the total mass is preserved, the exchange has both signs. Repeat it
until the first length being subtracted disappears. This produces a
realisation with fewer lengths among the same choices, contradicting
the definition of \(Y\).

If these groups contain \(h_0\) lengths of \(Y\), the \(2^{h_0}\)
subsets therefore give different records. There are at most
\[
       (n+1)^{\pi(T)}\prod_{g:\,w_g\le T}(1+w_g)
\]
records. Take base-two logarithms and use concavity to bound
\(\sum_g\log_2(1+w_g)\le G\log_2(1+W/G)\). Adding the count for
the groups with \(w_g>T\) proves the theorem.
\end{proof}

\begin{samepage}
\subsection*{The scale of the lower bound}

\begin{corollary}[The missing-pair class]\label{cor:pairclass}
Work with the first \(k\) primes \(P_k\). Suppose some optimum \(X\)
of size \(n=F(s)\) has the following property. There is a set
\(Q\subseteq P_k\), with \(q=|Q|\ge3\) and \(L=\prod_{a\in Q}a\),
such that each cycle length of \(X\) misses exactly two primes of \(Q\),
and \(n-s_a<L/a\) for every \(a\in Q\). Then the marginals \(s\)
have an optimum with at most
\[
 \binom{k}{2}\log_2\!\left(1+\frac{p_k}{k-1}\right)+O(k^2)
 =\tfrac12 k^2\log_2\log k+O(k^2)
\]
distinct lengths. The largest minimum support over the admissible
instances in this class is
\((\tfrac12+o(1))k^2\log_2\log k\).
\end{corollary}
\end{samepage}

\begin{proof}
The zero vector has the empty optimum, so take \(s\ne0\). For the pair
\(e=\{a,b\}\) use the common divisor \(d_e=L/(ab)\), and write \(d_ez_e\)
for the number of states in the group. Put \(z_e=0\) for an empty group.
The states missing \(a\) belong to exactly the groups \(\{a,b\}\).
Counting them gives
\[
  \sum_{b\in Q\setminus\{a\}}\frac{z_{\{a,b\}}}{b}
       =\frac{n-s_a}{L/a}<1 .
\]
Since \(b\le p_k\), the sum of the \(z_{\{a,b\}}\) in each row is less
than \(p_k\). Summing the rows counts each pair twice. It follows that
\(W\le\sum_e z_e<q p_k/2\), since \(w_e\) counts each used length
once and \(z_e\) counts it with its multiplicity. Spread over all
\(\binom{k}{2}\) possible pairs, assigning zero to unused pairs,
this gives average normalised mass below \(p_k/(k-1)=O(\log k)\).
The logarithm in the grouping bound is where \(\log\log k\) enters.

There are at most \(\binom{k}{2}\) nonempty groups.
The function \(G\log(1+W/G)\) increases in both arguments
(differentiate in \(G\) to get \(\log(1+x)-x/(1+x)\ge0\), where
\(x=W/G\)). These bounds on \(W\) and \(G\) give the displayed main term
in Theorem~\ref{thm:grouping}. For the error terms take
\(T=(\log(k+2))^2\). Every state misses two primes of \(Q\), so
\(2n=\sum_{a\in Q}(n-s_a)<L\sum_{a\in Q}1/a\).
In particular \(\log(n+1)=O(k\log k)\). Thus
\(\pi(T)\log_2(n+1)=o(k^2)\), and \(W/\sqrt T=O(k^2)\) since
\(p_k=O(k\log k)\). Finally \(p_k\sim k\log k\) gives the stated
asymptotic upper bound. The unique optimum of Theorem~\ref{thm:lower}
belongs to this class, including the inequalities on each \(n-s_a\).
It supplies the matching lower bound.
\end{proof}

\subsection*{Grouping by the large prime factors}

Another natural choice is to put two lengths in the same group if
they have the same prime factors above a threshold \(y\). Once the
group mass is known, every prime above \(y\) is accounted for.

\begin{samepage}
\begin{proposition}[Large-prime patterns]\label{prop:patterns}
Let \(P\) be a finite set of primes, \(M_P=\prod_{p\in P}p\), and
\(n=F(s)\). For \(y\ge2\) put
\[
 D_y(d)=\prod_{\substack{p\mid d\\p>y}}p,\qquad
 K_y=\prod_{\substack{p\in P\\p\le y}}p,\qquad
 H=\min\{n,\sigma(M_P)-1\},
\]
where \(\sigma\) denotes the sum of positive divisors. If some optimum
has \(G_y\) distinct values of \(D_y(d)\) on its lengths, then the
same marginals have an optimum with at most
\[
    G_y\log_2\bigl(1+\sigma(K_y)\bigr)+\pi(y)\log_2(1+H)
\]
distinct lengths. In particular, for \(P=P_k\) and \(y=\log\log k\),
the condition \(G_y=O(k^2)\) gives \(O(k^2\log\log k)\) lengths.
\end{proposition}
\end{samepage}

\begin{proof}
Group the lengths by \(D_y(d)\). In any group the normalised lengths
\(d/D_y(d)\) are distinct divisors of \(K_y\), so the sum of any
subset lies between \(0\) and \(\sigma(K_y)\). The subset has at most
\(n\) states and uses each divisor \(d>1\) of \(M_P\) at most once.
Hence its marginal at each \(p\le y\) lies between \(0\) and \(H\).
For \(p>y\), either every length of a given group is divisible by \(p\),
or none is. The exchange argument of Theorem~\ref{thm:grouping}
therefore counts all the lengths using these group sums and small-prime
marginals alone.

We have \(\log\sigma(K_y)\le\sum_{p\le y}\log(1+p)=O(y)\).
For the first \(k\) primes, \(\log(1+H)\le\log\sigma(M_{P_k})
=\sum_{p\in P_k}\log(1+p)=O(k\log k)\), uniformly in the marginal
sizes. Taking \(y=\log\log k\) for sufficiently large \(k\) gives
\(\pi(y)\log_2(1+H)=o(k^2)\). This proves the final assertion.
\end{proof}

For example, an optimum has \(G_y=O(k^2)\) if every cycle misses at
most two primes above \(y\). The same conclusion holds for missing
triples if every pair occurs in only \(O(1)\) distinct triples.
Neither example needs a bound on \(n-s_a\).

The distinction between the two ways of grouping matters already in
Theorem~\ref{thm:lower}. Take \(y=\log\log k\). All primes in \(Q\)
exceed \(y\). For every marker \(r_h>y\) the large-prime part of
\(d_e r_h\) is the full length \(d_e r_h\). The superincreasing
markers leave at most \(1+\log_2 y\) markers at most \(y\), giving
\(\binom q2(t-O(\log y))=(\tfrac12-o(1))k^2\log_2\log k\) different
large-prime parts. Grouping by the missing pair alone uses just
\(\binom q2\) groups and has \(W=O(k^2\log k)\).

\subsection*{How many lengths can one pair carry?}

\begin{samepage}
\begin{proposition}[One pair]\label{prop:onepair}
In Corollary~\ref{cor:pairclass}, fix one witnessing optimum \(X\)
and the normalised masses \(z_e\) of its pair groups. Consider the
realisations with these marginals and masses in which each length
misses exactly two primes of \(Q\). Every such realisation with
smallest total support uses
\[
       O\!\left(1+\sqrt{\frac{z_e}{\log(2+z_e)}}\right)
\]
distinct lengths in each group \(e\). Examples attain this order in
one group.
\end{proposition}
\end{samepage}

The restriction to these lengths fixes the total size at
\(\sum_e d_ez_e=F(s)\). Allowing other lengths could add states
outside the groups while preserving the same \(z_e\).

\begin{proof}
Choose a support-minimising member \(Y\) of the stated family. Such
a member exists because the family contains \(X\) and has fixed
total size. In one group write \(d=d_e m\) and \(z=z_e\). The sum of
the positive integers \(m\), with multiplicities, is \(z\), which
settles the claim for bounded \(z\). For large \(z\), split the lengths
at a threshold \(U\). Each \(m>U\) uses more than \(U\) units of mass,
so there are at most \(z/U\) such lengths. For \(m\le U\) we use the
prime marginals to count subsets. This gives at most
\(\log_2(1+z)+O(U/\log(2+U))\) lengths, as we show below. To balance
the two terms that depend on \(U\), take \(U=\sqrt{z\log(2+z)}\).

Let \(\mathcal M\) be the distinct used values \(m\le U\). To
distinguish subsets \(\mathcal S\subseteq\mathcal M\), record
\[
 \sum_{m\in\mathcal S}m,\qquad
 \left(\sum_{\substack{m\in\mathcal S\\p\mid m}}\frac mp\right)_
                      {p\le U,\ p\ \mathrm{prime}} .
\]
The first coordinate preserves the group mass. For a prime \(p\mid d_e\)
this already preserves its marginal. For \(p\nmid d_e\) and \(p\le U\),
the corresponding coordinate times \(pd_e\) gives the marginal of the
chosen subset. A prime larger than \(U\) cannot divide any \(m\) in this
subset. Equal records would therefore allow us to exchange copies in
this group up to the first disappearing length, as in
Theorem~\ref{thm:grouping}. This would reduce the total support of \(Y\).

There are at most \(1+z\) choices of the first coordinate. For each
\(p\le U\), the distinct possible values \(m/p\) belong to
\(\{1,\ldots,j_p\}\), where \(j_p=\lfloor U/p\rfloor\). Their subset
sums are at most \(j_p(j_p+1)/2\). Taking logarithms gives
\[
 |\mathcal M|
 \le \log_2(1+z)+2\sum_{p\le U}\log_2(1+U/p).
\]
For \(U\ge2\) the last sum, up to the choice of logarithm base, is
bounded by
\[
   \pi(U)\log 2+\sum_{p\le U}\log(U/p)
    =\pi(U)\log 2+\int_2^U\frac{\pi(t)}t\,dt
    =O\!\left(\frac U{\log(2+U)}\right).
\]
The integral identity follows by summing \(\int_p^U dt/t\).
For the estimate, split at \(\sqrt U\) and use
\(\pi(t)=O(t/\log t)\). Adding \(z/U\) for the large values of \(m\)
proves the bound in every group of the same \(Y\).

\smallskip\noindent\emph{Sharpness.}
The scale in the bound suggests using many distinct primes of comparable
size. Let \(R\) be the primes in \((x,2x]\), for \(x\ge3\), and put
\(w=2\sum_{r\in R}r\). Choose distinct primes \(a,b,c>4w\) and take
\(Q=\{a,b,c\}\). Work over an initial prime set containing
\(\{2\}\cup R\cup Q\), with all unused marginals zero. Set
\[
     X_*=\sum_{r\in R}C_{2ra}+C_b+C_c,\qquad n=aw+b+c.
\]
Its \(Q\)-marginals are \(aw,b,c\), respectively. A length containing
two primes of \(Q\) would already exceed one of these marginals.
Thus every realisation has size at least their sum \(n\).
The witness attains equality, forcing every state of every optimum
to be counted by exactly one prime of \(Q\). The three normalised
group masses are \(w,1,1\), and the missing masses satisfy
\(b+c<bc,\ aw+c<ac,\ aw+b<ab\). The marginals are admissible since
\(n<abc\).

The unit groups force \(C_b\) and \(C_c\). As \(s_2=aw\), every state
in the remaining group lies on an even cycle. For each \(r\in R\)
we have \(s_r=2ra\), and each cycle contributing to \(s_r\) has
length divisible by \(2ra\). This forces exactly one copy of
\(C_{2ra}\). These cycles exhaust the remaining group, proving
uniqueness. Its \(|R|\) distinct lengths have normalised mass \(w\).
The prime number theorem gives \(|R|=\Theta(x/\log x)\) and
\(w=\Theta(x^2/\log x)\), so \(|R|=\Theta(\sqrt{w/\log w})\).
The corresponding estimates for sums of primes are classical
\cite[Theorem~1.4]{axler}.
\end{proof}

\section{What forces a large support?}

A cycle of length \(ij\), for distinct primes \(i,j\), contributes
\(ij\) states to both marginals. We could obtain the same marginals
with \(j\) copies of \(C_i\) and \(i\) copies of \(C_j\), at a cost
of \(2ij\) states. This gives two ways to vary the optimisation problem.
How many lengths suffice if we drop the size requirement? What if we
keep the prescribed size but allow negative multiplicities?
If signed copies of \(C_1\) are available, their coefficient can
adjust the size by any integer while leaving every marginal unchanged.
We ask how short a fixed list of lengths greater than one will suffice.

\begin{proposition}\label{prop:signed}
Let \(P=P_k\), \(k\ge4\), and let \(s\) be admissible. Write
\(S=\sum_{p\in P}s_p\).
\begin{enumerate}[label=(\alph*),nosep]
\item For every integer \(n\) there is a formal sum with signed
integer multiplicities, marginals \(s\) and total size \(n\), supported
on \(C_{p_1},\dots,C_{p_k},C_6,C_{35}\).
\item With nonnegative multiplicities the sum \(\sum_p(s_p/p)C_p\)
realises \(s\) on at most \(k\) lengths and has size \(S\).
\end{enumerate}
\end{proposition}

\begin{proof}
The prime-length sum in (b) is our starting point for (a). The trade
above preserves the marginals and reduces the size by \(ij\) each
time we introduce one \(ij\)-cycle. Since \(\gcd(6,35)=1\), choose
integers \(z,w\) with \(6z+35w=S-n\). Perform the trade for \(2,3\)
with coefficient \(z\) and for \(5,7\) with coefficient \(w\). This
leaves multiplicities
\[
  s_2/2-3z,\quad s_3/3-2z,\quad s_5/5-7w,\quad s_7/7-5w
\]
on the first four prime lengths and \(s_p/p\) on the others. The
total size is \(S-6z-35w=n\).
\end{proof}

\paragraph{Why \(k+2\) fixed nontrivial lengths are needed when \(k\ge4\).}
Choose \(k+1\) nontrivial lengths \(d_j\), with prime sets \(S_j\).
Divide each marginal equation for \(p\) by \(p\) and keep the size
equation. The integer matrix \(V\) for these \(k+1\) equations has
\[
 \det V=\frac{\prod_j d_j}{M}\,
 \det\begin{pmatrix}
   \mathbf 1_{S_1}&\cdots&\mathbf 1_{S_{k+1}}\\
   1&\cdots&1
 \end{pmatrix}.
\]
If \(V\) is nonsingular, every prime appears. Since there are \(k+1\)
nonempty sets, some prime appears twice. It divides \(\prod_j d_j/M\),
so \(|\det V|>1\). Thus in every case the columns span a proper
sublattice of \(\mathbb Z^{k+1}\). To cover all targets one would
already have to represent the normalised unit vectors
\((\mathbf e_i,0)\) and \((\mathbf 0,1)\), whose marginals are
admissible for \(k\ge2\). Together with Proposition~\ref{prop:signed},
this proves the optimality of \(k+2\) for a selection fixed in advance
when \(k\ge4\).

\paragraph{Fewer primes and fixed points.}
For \(k=3\), all six singleton and pair lengths suffice because
\(\gcd(6,10,15)=1\). The target \(s=(0,0,0), n=1\) requires six
lengths even if they may be chosen after seeing the target.
Indeed \(S-n=-1=6x_6+10x_{10}+15x_{15}+60x_{30}\), so reduction
modulo \(5,3,2\) forces each of \(x_6,x_{10},x_{15}\) to be nonzero.
In \(n-s_3-s_5\) all surviving terms other than \(2x_2\) are divisible
by \(15\), so \(2x_2\equiv1\pmod{15}\). The other two singletons
are forced by \(3x_3\equiv1\pmod{10}\) and \(5x_5\equiv1\pmod6\).
In the order \(2,3,5,6,10,15,30\) a witness is
\((-7,7,-1,-1,2,-1,0)\).
For \(k=2\), the only available pair is \(6\), so the signed
size equation has a solution precisely when \(n\equiv S\pmod 6\).
If signed fixed points are allowed, \(x_p=s_p/p\) and \(x_1=n-S\)
give a solution for every \(k\ge1\).

There is also a comparison with general lattice bounds. For \(k\ge3\)
all full-rank minors of the unnormalised matrix with columns
\(d_S(\mathbf 1_S,1)\) are divisible by \(M\), since the entries in
row \(p\) are divisible by \(p\). Taking the \(k\) singleton columns
and one of the pair columns \(6,10,15\) gives minors with absolute
values \(6M,10M,15M\), so the greatest common divisor of all full-rank
minors is \(M\). Applying Theorem~1 of~\cite{aadlo} with the minor
\(6M\) gives a signed support bound of \(k+3\). The explicit
construction above gives \(k+2\) for \(k\ge4\).
For comparison, see also the lattice bounds of Dubey and Liu
\cite{dubeyliu}. For general nonnegative matrices the lower bounds
of Berndt et al.~\cite{bjms} can reach order \(m\log\|A\|\) for
\(m\) rows. The sharper estimate in Corollary~\ref{cor:pairclass}
uses two properties of one optimum of size \(n\). Every cycle length
misses exactly two primes of the same set \(Q\), and the missing mass
in each row satisfies \(n-s_a<L/a\) for \(a\in Q\), where
\(L=\prod_{a\in Q}a\).

\section{What happens with four to eight primes?}\label{sec:computations}

For the first four primes, every admissible vector has an optimum
using at most twelve lengths, and some vectors require all twelve.
For five through eight primes, each row of Table~\ref{tab:data}
certifies one vector whose unique optimum needs the stated number of
lengths. The corresponding maxima remain unknown.
The \href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/c1333b7b2dd22d4e061254dc943d064508e3f92a/unique-quotient-cycle-lengths}{computational supplement}
contains the data and two checks. From its directory, run
\texttt{python -B verify.py} to verify the five examples and
\texttt{python -B all\_four.py} (with NumPy) to reproduce the
four-prime maximum.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrl}
\toprule
$k$ & Distinct lengths & States in the unique optimum & Consequence\\
\midrule
4 & 12 & 246        & $m(4)=12$\\
5 & 21 & 2\,051     & $m(5)\ge21$\\
6 & 30 & 20\,185    & $m(6)\ge30$\\
7 & 43 & 343\,463   & $m(7)\ge43$\\
8 & 58 & 6\,526\,232 & $m(8)\ge58$\\
\bottomrule
\end{tabular}
\caption{Each row describes the unique minimum-size cycle sum for one
admissible marginal vector. Only the four-prime search covered all
admissible vectors.}
\label{tab:data}
\end{table}

\paragraph{Why the four-prime maximum is exact.}
Here $M=210$. The coordinates $s_p/p$ range from $0$ to $M/p-1$,
giving $105\cdot70\cdot42\cdot30=9\,261\,000$ vectors.
A dynamic programme processes the fifteen nontrivial divisors of $210$
one at a time. At each vector it minimises
$16|X|+|\Len(X)|$. The factor $16$ makes one state more expensive than
all fifteen support entries together. The first copy of length $d$ costs
$16d+1$, and each further copy costs $16d$. For exactly $98$ vectors,
the minimum support among their optima is twelve. The four-prime row uses
$s=(160,117,165,175)$.

\paragraph{How to certify a single row.}
Suppose a proposed cycle sum has $n$ states and contains no fixed point.
Count all $n$-state realisations of its marginals, this time allowing fixed
points. A count of one proves both optimality and uniqueness. Indeed,
any smaller realisation could be padded to size $n$ with fixed points,
giving a different realisation at size $n$.

For $k=5$ and $6$ the marginal vectors in the table, in increasing
prime order, are respectively
\[
 (1008,1332,1110,1218,1947),\qquad
 (10242,19101,15275,11963,15136,15678).
\]
For these two rows and the displayed four-prime row, an integer checker
branches on cycle multiplicities. At a branch it can discard a residual
vector if an integer linear functional takes a value there that the
remaining columns cannot realise. It checks each such exclusion, checks
that every remaining multiplicity was tried and counts the surviving
solutions. The three search trees contain respectively $17$, $95$ and
$893$ nodes in order of increasing $k$. Each has exactly one solution.

\paragraph{Passing from six primes to seven and eight.}
There is a shorter verification for the two largest rows. Start with
the certified six-prime optimum $X$. Multiply each of its lengths by
$q=17$, keeping each multiplicity, and adjoin one copy of each of
thirteen lengths coprime to $17$, totalling $318$ states.
The new support is $30+13=43$. At the next step take $q=19$ and adjoin
fifteen lengths totalling $435$ states, giving $43+15=58$.
The file \texttt{data/lifts.json} in the supplement lists the added
lengths for both steps.

Why can no different optimum arise? Write $H$ for the added cycles at
one step and $t=|H|$. In any competing realisation padded to the proposed
size, the new $q$-marginal fixes the number of states on $q$-divisible
cycles. The remaining cycles therefore form a system $Y$ of size $t$.
For every old prime $p$, the cycles divisible by both $p$ and $q$
contribute a multiple of $pq$ to the $p$-marginal. Consequently
\[
       s_p(Y)\equiv s_p(H)\pmod{pq}.
\]
There are respectively $486$ and $2\,640$ vectors in $[0,t]^{k-1}$
satisfying these congruences. Counting all realisations across those
vectors gives just one, namely $H$. After removing it and dividing the
remaining lengths by $q$, we recover the preceding optimum by uniqueness.
The check allows fixed points in $Y$, so it also excludes smaller solutions
by the padding argument.

The count in this last step uses a recursion on the old primes.
For a chosen prime $p$, split the cycles into those with $p\nmid d$ and
those with $p\mid d$. The first part has size $t-s_p$. Dividing the
lengths of the second part by $p$ gives size $s_p/p$. Enumerate the ways
to distribute the other marginals between these two parts and recurse.
Each cycle sum determines its split uniquely. At the end of the
recursion only fixed points remain. All counts use integer arithmetic.

For comparison, the marked-pair construction of Lemma~\ref{lem:marked}
also gives small examples directly. With $Q=\{23,29,31,37\}$ and
$R=\{2,3\}$ its unique optimum has $12$ lengths and $26\,750$ states.
With $Q=\{37,41,43,47\}$ and $R=\{2,3,7\}$ the counts are $18$ and
$126\,696$. With $Q=\{11,13,17\}$ and $R=\{2,3\}$, multiplying all
lengths by $5\cdot7$ as in Remark~\ref{rem:lift} gives $6$ lengths and
$7\,175$ states.

\section{Open problems}

\begin{question}
Is $m(k)=\Theta(k^2\log\log k)$ for the first $k$ primes?
\end{question}

The lower bound comes from lengths missing exactly two primes of $Q$.
Corollary~\ref{cor:pairclass} gives the matching leading constant within
the stated pair class. One way to reach the same order for arbitrary
admissible marginals would be to find an optimum whose lengths admit
the grouping of Theorem~\ref{thm:grouping} with $G=O(k^2)$ and
$W=O(k^2(\log k)^C)$ for some fixed $C>0$. Taking
$T=\max\{2,(\log k)^{2C}\}$ would then give the desired upper bound.
The example in Theorem~\ref{thm:lower} explains why simply grouping
by the primes larger than $\log\log k$ need not suffice.

Can cycles missing three primes force more lengths than the pair class?
For pairs, reducing row \(a\) modulo \(b\) leaves just the term for
\(\{a,b\}\). For triples, every group \(\{a,b,c\}\) can contribute a
term to that same congruence, one for each possible third prime \(c\).
Understanding that ambiguity could also
decide whether $m(k)/(k^2\log_2\log k)$ has a limit.

There is a separate algorithmic question. Given the marginals $s$, how
quickly can one compute $F(s)$? The examples proving the lower bound
have large support, yet the proof recovers their optima from congruences
and marker marginals. A bound on how many lengths must occur leaves room
for an efficient way to find them.

\appendix

\section{Further details on the pair construction}\label{app:pair-checks}

\subsection*{A boundary case with nine forced lengths}

\begin{remark}[why the marker inequality is strict]\label{rem:strict}
When a marker equals the sum of earlier markers, the last part of the proof
can fail. Take \(Q=\{31,41,59,229\}\) and markers \(2,3,5\).
The row inequalities still hold. The six bases \(d_e\) split into
two triples of equal sum, since
\[
 59(31+41+229)=31\cdot41+31\cdot229+41\cdot229=17\,759 .
\]
In each group of one triple replace the three normalised lengths
\(2,3,5\) by \(5,5\). In each group of the other use \(2,2,3,3\).
Every group still has size ten in its own units, and the equality of the
two sums preserves each marker marginal. The size bound in the lemma
used only the row inequalities, so this common size \(355\,180\) is
still optimal. The original witness has 18 distinct lengths. The
exchange produces an optimum with nine, the minimum for these marginals,
as we now verify.
\end{remark}

Each of the six pair groups has normalised size ten. If a group bearing
the marker \(3\) had only one length, its normalised length would both
divide ten and be divisible by three. Hence every group bearing \(3\)
uses at least two lengths. A support of at most eight would put all of
the \(3\)-marginal in at most two groups.

The six bases sum to \(35\,518\). The total \(3\)-marginal divided by
three is therefore \(35\,518=\sum_e h_ed_e\), where \(h_e\)
is the normalised mass bearing the marker in group \(e\), divided by
three. A positive \(h_e\) can only be \(1,2,3\). Of the six bases,
three are divisible by \(59\). For each of the other three bases,
the possible residues of its positive contribution modulo \(59\) form
one of the sets
\[
 \{8,16,24\},\qquad \{19,38,57\},\qquad \{32,5,37\}.
\]
The target is divisible by \(59\). No set contains zero and no two
entries from different sets sum to zero modulo \(59\). A sum supported
on at most two groups would therefore use only bases divisible by
\(59\). After dividing by \(59\), we would have to make \(602\) with
at most two of \(229,41,31\), using coefficients at most three. With
no \(229\) the sum is at most \(216\). With one or two copies of \(229\)
it is at most \(2\cdot229+3\cdot41=581\). Three copies already exceed
\(602\). Thus at least three groups bear the marker \(3\), and at least
nine lengths occur. The exchange in Remark~\ref{rem:strict} attains nine.

\subsection*{What a single row determines}

\begin{remark}[the arithmetic of one row]\label{rem:related}
The congruence in \eqref{eq:pair-mass-row} has a classical interpretation.
After we know that every cycle misses a pair, row \(a\) has precisely
the generators \(H_a/c\) for \(c\in Q\setminus\{a\}\), with \(H_a=L/a\).
For the additive semigroup generated by these numbers, \(H_a\) is
the unique Betti element. A row total \(u\) in the semigroup admits more
than one factorisation exactly when \(u-H_a\) belongs to the semigroup
\cite[arXiv version, Proposition~1(a) and Example~12]{gor}. Here \(u=b_a<H_a\).
Related complementary-product formulas appear in
\cite[Theorems~3.1--3.2]{autry} and \cite[Proposition~5.5]{ck}.
Aliev et al.\ use signed complementary products in a support lower bound
\cite[proof of Theorem~2]{aliev2018}. In Lemma~\ref{lem:marked}, the
size and the marginal counts must first force every cycle to miss
exactly two primes of \(Q\). The row calculation then fixes the mass
of each pair. It still leaves open which lengths share that mass.
The size restriction matters even in the example
with \(Q=\{5,7,11\}\). The marginals of \(C_{10}+C_{14}+C_{22}\) also occur
in \(23C_2+2C_5+2C_7+2C_{11}\), whose size is \(92\) instead of \(46\).
\end{remark}

Eisenbrand and Shmonin~\cite[introduction]{es} illustrate how a single
representation can require many generators. In their example each of
several coordinates must represent \(2^m-1\) with powers of two. This
takes at least \(m\) summands per coordinate, and a final coordinate
fixes the total number of summands at the sum of these minima. Thus each
coordinate uses each power \(2^i\), \(0\le i<m\), once. Our size
counts states. Once the pair masses are fixed, each group can contribute
at most \(d_e r_t\) states to the largest marker. The observed marginal
is the sum of these maxima, so every group contributes its marked
cycle. Applying the same argument to the remaining mass recovers all
the smaller markers.

\subsection*{How large must the primes be?}

For the instance with \(k=271\) from Remark~\ref{rem:slow}, the primes
of \(Q\) run from \(103\) to \(1741\), every private prime is at most
\(101\), and every endpoint of a chosen pair is at least \(1399\).
For any assignment of the private primes to these pairs, the
normalised row totals satisfy
\[
 \max_a\frac{a b_a}{L}
 \le 2\sum_{p\in Q}\frac1p-\frac{2}{1741}
              +\frac{101}{1399}<0.997 .
\]
The rational sum can be evaluated directly. It also gives
\(n/L\le(\rho/2)\max_a(ab_a/L)<1\). Finally \(1399>0.8\cdot1741\)
gives \(d_{e(u)}<2d_{\min}\), as in the proof of Theorem~\ref{thm:lower}.

For comparison, one may optimise the simpler construction in
Remark~\ref{rem:lift}, in which the unused primes have saturated
marginals. For each suffix \(Q=\{p_{j_0},\ldots,p_k\}\) with \(q\ge3\),
the largest reciprocal sum in \eqref{eq:pair-row-budget} occurs in the
row \(a=p_k\). For each \(t\ge1\) the greedy marker sequence has the
smallest possible sum of \(t\) markers. This follows inductively since
both the next admissible prime and the running sum increase with the
previous sum. We also allow the unmarked construction with \(t=0\) and
\(w=1\). The support to maximise over feasible choices is consequently
\(\max(1,t)\binom q2\).

\begin{center}
\begin{tabular}{rrrr}
\toprule
\(k\) & First index \(j_0\) & Markers \(t\) & Largest support in this family\\
\midrule
100           & 5         & 0 & \(4\,560\)\\
\(1\,000\)    & 243       & 2 & \(573\,806\)\\
\(10\,000\)   & \(1\,528\)  & 2 & \(71\,783\,256\)\\
\(100\,000\)  & \(9\,681\)  & 2 & \(8\,157\,612\,080\)\\
\(1\,000\,000\) & \(61\,701\) & 2 & \(880\,405\,951\,700\)\\
\bottomrule
\end{tabular}
\end{center}
The two markers in the last four examples are \(2,3\). These are maxima
over the suffix construction described above.

The asymptotic choice of parameters stops producing markers altogether
when the budget \(W\) falls below two. For example, \(W=1\) for every
integer \(k\) from \(84\) to \(896\,677\). A sufficient threshold for all
the estimates used in Theorem~\ref{thm:lower} is
\[
 k\ge k_0=11\left\lceil\frac{\exp(\exp(11))}{11}\right\rceil .
\]
Here are the estimates. Put \(x=\log k\) and \(y=\log x\). Then
\(y\ge11\), \(x>59874\), and \(y/x\le11/59874\). Using
\(m\log m<p_m<m(\log m+\log\log m)\) for \(m\ge6\)
\cite[(3.12)--(3.13)]{rosser62} gives
\[
 \rho\le\frac{y}{x-\log y}<0.000185,\qquad
 W\rho\le\frac{1}{y(1-\log y/x)}<0.091,\qquad
 \frac{\max U}{p_k}<\frac{1+y/x}{y}<0.091 .
\]
The smallest of the largest \(2|U|\) endpoints has index \(m>9k/11\),
so \(p_m/p_k>9(x-1)/(11(x+y))>0.817\). The same estimates give
\(W<p_{j_0}\) and \(W/p_k<1/(ky^2)\). In particular, every row
ratio is less than \(0.091+0.091/0.8<0.207\), \(n<L\), and
\(d_{e(u)}<2d_{\min}\).
At \(k=k_0\), the mean value theorem gives
\(0\le y-11<11/(\exp(\exp(11))e^{11})\). Hence \(j_0=k_0/11\)
and \(W=494\). The greedy markers at this threshold are
\(2,3,7,13,29,59,127,241\). Their sum is \(481\), and the next
candidate, \(487\), exceeds the remaining budget.


\begin{thebibliography}{99}
\bibitem{aadlo} I.~Aliev, G.~Averkov, J.~A.~De Loera and T.~Oertel.
Sparse representation of vectors in lattices and semigroups.
\href{https://doi.org/10.1007/s10107-021-01657-8}{\emph{Math.\ Program.} 192 (2022), 519--546}.
\bibitem{ach} I.~Aliev, M.~Celaya and M.~Henk. Sparsity and proximity
transference in integer programming.
\href{https://doi.org/10.1007/s10107-024-02191-z}{\emph{Math.\ Program.} 216 (2026), 29--48}.
\bibitem{aliev2018} I.~Aliev, J.~A.~De Loera, F.~Eisenbrand, T.~Oertel and
R.~Weismantel. The support of integer optimal solutions.
\href{https://doi.org/10.1137/17M1162792}{\emph{SIAM J.\ Optim.} 28 (2018), 2152--2157}.
\bibitem{aliev2017} I.~Aliev, J.~A.~De Loera, T.~Oertel and C.~O'Neill.
Sparse solutions of linear Diophantine equations.
\href{https://doi.org/10.1137/16M1083876}{\emph{SIAM J.\ Appl.\ Algebra Geom.} 1 (2017), 239--253}.
\bibitem{autry} J.~Autry, P.~Graves, J.~Loucks, C.~O'Neill,
V.~Ponomarenko and S.~Yih. Square-free divisor complexes of certain
numerical semigroup elements.
\href{https://doi.org/10.2140/involve.2021.14.1}{\emph{Involve} 14 (2021), 1--9}.
\bibitem{axler} C.~Axler. On the sum of the first $n$ prime numbers.
\href{https://doi.org/10.5802/jtnb.1081}{\emph{J.\ Théor.\ Nombres Bordeaux} 31(2) (2019), 293--311}.
\bibitem{bjms} S.~Berndt, H.~Brinkop, K.~Jansen, M.~Mnich and T.~Stamm.
New support size bounds for integer programming, applied to makespan
minimization on uniformly related machines.
\href{https://doi.org/10.4230/LIPIcs.ISAAC.2023.13}{\emph{ISAAC 2023}, LIPIcs 283, 13:1--13:18}.
\bibitem{bridoux} F.~Bridoux, C.~Crespelle, T.~H.~D.~Phan and A.~Richard.
Dividing sum of cycles in the semiring of functional digraphs.
\href{https://doi.org/10.1007/s11047-026-10065-w}{\emph{Natural Computing} 25 (2026), article 11}.
Also \href{https://arxiv.org/abs/2504.11943v2}{arXiv:2504.11943v2}.
\bibitem{cpr} C.~Crespelle, T.~H.~D.~Phan and A.~Richard.
Tensor product of functional graphs: algorithms for factorization and
polynomial root-finding restricted to the cycle part.
\href{https://hal.science/hal-05392325v1}{HAL hal-05392325v1 (2025)}.
Also \href{https://doi.org/10.2139/ssrn.5316210}{SSRN 5316210}.
\bibitem{cdop} S.~Cyrusian, A.~Domat, C.~O'Neill, V.~Ponomarenko, E.~Ren
and M.~Ward. On numerical semigroup elements and the $\ell_0$ and
$\ell_\infty$ norms of their factorizations.
In \emph{The Ideal Theory and Arithmetic of Rings, Monoids, and Semigroups},
\href{https://doi.org/10.1090/conm/836/16705}{\emph{Contemp.\ Math.} 836 (2026), 95--108}.
\bibitem{ck} S.~Cyrusian and N.~Kaplan. Ordinarization numbers of
numerical semigroups.
\href{https://doi.org/10.1080/00927872.2026.2615092}{\emph{Communications in Algebra}, published online 11 February 2026}.
Also \href{https://arxiv.org/abs/2506.10222v2}{arXiv:2506.10222v2}.
\bibitem{dennunzio2018} A.~Dennunzio, V.~Dorigatti, E.~Formenti, L.~Manzoni
and A.~E.~Porreca. Polynomial equations over finite, discrete-time
dynamical systems.
\href{https://doi.org/10.1007/978-3-319-99813-8_27}{\emph{Cellular Automata (ACRI 2018)}, LNCS 11115, 298--306}.
\bibitem{dore2026} F.~Doré, K.~Perrot, A.~E.~Porreca, S.~Riva and
M.~Rolland. Infinite trees for division and roots over finite
discrete-time dynamical systems.
\href{https://doi.org/10.1007/s11047-026-10068-7}{\emph{Natural Computing} 25 (2026), article 16}.
\bibitem{dress} A.~W.~M.~Dress and C.~Siebeneicher. The Burnside ring of
the infinite cyclic group and its relations to the necklace algebra,
\(\lambda\)-rings, and the universal ring of Witt vectors.
\href{https://doi.org/10.1016/0001-8708(89)90027-3}{\emph{Adv.\ Math.} 78 (1989), 1--41}.
\href{https://www.math.uni-bielefeld.de/~sieben/lothar/burnside_ring_of_cyclic_group.pdf}{Author version}.
\bibitem{dubeyliu} Y.~Dubey and S.~Liu. On the smallest support size of
integer solutions to linear equations.
\href{https://doi.org/10.1007/s10107-025-02202-7}{\emph{Math.\ Program.} 214 (2025), 789--800}.
\bibitem{es} F.~Eisenbrand and G.~Shmonin. Carathéodory bounds for integer
cones. \href{https://doi.org/10.1016/j.orl.2005.09.008}{\emph{Oper.\ Res.\ Lett.} 34 (2006), 564--568}.
\bibitem{gor} P.~A.~García-Sánchez, I.~Ojeda and J.~C.~Rosales. Affine
semigroups having a unique Betti element.
\href{https://doi.org/10.1142/S0219498812501770}{\emph{J.\ Algebra Appl.} 12 (2013), 1250177}.
Also \href{https://arxiv.org/abs/1203.4138v2}{arXiv:1203.4138v2}.
\bibitem{jansen2025} K.~Jansen, F.~Ohnesorge, L.~Pirotton and M.~Tutas.
The support of bin packing is exponential.
\href{https://arxiv.org/abs/2512.02758v2}{arXiv:2512.02758v2 (2026)}.
Earlier version by K.~Jansen, L.~Pirotton and M.~Tutas in
\href{https://doi.org/10.4230/LIPIcs.ESA.2025.48}{\emph{ESA 2025}, LIPIcs 351, 48:1--48:16}.
\bibitem{kuosadiv} N.~Kuosa. Division of Explicit Finite Dynamical Systems
Is NP-Complete. Preprint, 2026, \texttt{hexagon:2611.00886}.
\bibitem{naquin} É.~Naquin and M.~Gadouleau. Factorisation in the semiring
of finite dynamical systems.
\href{https://doi.org/10.1016/j.tcs.2024.114509}{\emph{Theoret.\ Comput.\ Sci.} 998 (2024), 114509}.
\bibitem{porrecarolland} A.~E.~Porreca and M.~Rolland.
Injective and pseudo-injective polynomial equations: From permutations
to dynamical systems. \href{https://arxiv.org/abs/2604.04065v2}{arXiv:2604.04065v2 (2026)}.
\bibitem{rosser62} J.~B.~Rosser and L.~Schoenfeld. Approximate formulas
for some functions of prime numbers.
\href{https://doi.org/10.1215/ijm/1255631807}{\emph{Illinois J.\ Math.} 6 (1962), 64--94}.
\end{thebibliography}
\end{document}